\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{lake}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=lake,linkcolor=lake,citecolor=lake,pdfauthor={Daniel Cahill},pdftitle={Finite parameters for Rota--Baxter operators on free nilpotent groups of class two}}
\newtheorem{thm}{Theorem}

\newcommand{\Z}{\mathbb Z}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ai}{\par\medskip\noindent\textbf{Author and AI contributions.}
Daniel Cahill directed the research. OpenAI's ChatGPT developed the proofs, checked the arguments and drafted the manuscript.}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\color{lake}\small\textsc{Mathematics}\hfill 30 December 2026}\par
\vspace{2pt}\hrule\vspace{14pt}
{\raggedright\LARGE\bfseries\color{ink}Finite parameters for Rota--Baxter operators on free nilpotent groups of class two\par}
\medskip\noindent{\large Daniel Cahill}\par\medskip

\newcommand{\dd}{\delta}
\newcommand{\pr}{\operatorname{pr}_2}
\newcommand{\gr}{\Gamma}
\linespread{1.08}\selectfont
\begin{abstract}
A Rota--Baxter operator on a free nilpotent group of class two is determined by its values on the free generators and their basic commutators. We give finite equations on these values that are necessary and sufficient, together with a formula for the unique resulting operator. The equations allow arbitrary prescribed generator images in every finite rank. The classification and reconstruction are formalized in Lean~4.
\end{abstract}

\section{The extension problem}
Fix $n\ge2$ and let $G=F_n/\gamma_3(F_n)$ with free generators $x_1,\ldots,x_n$. Here $\gamma_3(F_n)=[[F_n,F_n],F_n]$. A group Rota--Baxter operator of weight one \cite{GLS} is a map $B:G\to G$ satisfying
\begin{equation}\label{rb}
 B(g)B(h)=B\bigl(gB(g)hB(g)^{-1}\bigr)\qquad(g,h\in G).
\end{equation}
Bardakov and Sangare \cite[Questions 8.2 and 8.3]{BS} ask for the extensions of prescribed rank-three data when $|\Delta|>1$ and for a classification in general rank. Their Theorems 5.3 and 5.9 give rank-specific extension results. We work with fixed generators and distinguish operators as functions. Our result applies for every value of the determinant in their Theorem 5.9.

The induced product $g\circ h=gB(g)hB(g)^{-1}$ explains why prescribing the $B(x_i)$ alone may leave freedom. Bardakov and Gubarev \cite[Theorem 7.2]{BG} recover values on the subgroup generated under $\circ$. To capture the remaining freedom we prescribe a second tuple on a basis of the ordinary derived group. The main point is to test the two tuples together without knowing $\circ$ in advance.

Write $[a,b]=aba^{-1}b^{-1}$. In class two this equals $a^{-1}b^{-1}ab$. Put $D=[G,G]$, $I=\{(i,j):1\le i<j\le n\}$ and $z_{ij}=[x_i,x_j]$ for all $i,j$. Thus $z_{ji}=z_{ij}^{-1}$ and $z_{ii}=1$. We will verify that $D$ is free abelian on $(z_p)_{p\in I}$.

Take arbitrary $b_i\in G$ and $c_p\in G$ for $p\in I$. Our first requirement is
\begin{equation}\label{compatible}
 [c_p,c_q]=1\qquad (p,q\in I).
\end{equation}
It gives a homomorphism $F:D\to G$ by $F(\prod z_p^{m_p})=\prod c_p^{m_p}$. We allow $c_p$ outside $D$. This distinction matters when comparing with the finite extraspecial setting, where Savelyev \cite[Theorem 1]{Sav} proves preservation of the center under the hypotheses there.

\newpage
\section{The finite equations}
For $u=(u_1,u_2)\in G^2$ put $\delta u=u_1u_2^{-1}$ and $\pr u=u_2$. Define
\[
 A_i=(x_i b_i,b_i),\qquad \beta(d)=(dF(d),F(d))\quad(d\in D).
\]
Since $D$ is central, $\beta$ is a homomorphism. The universal property of $G$ gives the unique homomorphism $\alpha:G\to G^2$ with $\alpha(x_i)=A_i$. Both coordinates of $[u,v]$ lie in $D$, so the test
\[
 \mathcal T(u,v)\quad\Longleftrightarrow\quad
 F\bigl(\delta[u,v]\bigr)=\pr[u,v]
\]
always makes sense. Impose the two families of equations
\begin{equation}\label{pass}
 \mathcal T(A_i,A_j),\qquad
 \mathcal T(A_i,\beta(z_{jk}))\qquad(1\le i,j,k\le n).
\end{equation}
For instance the first family asks that
$F([x_ib_i,x_jb_j][b_i,b_j]^{-1})=[b_i,b_j]$.
For $j<k$, the second family reduces to
\[
 F([x_i,c_{jk}])=[b_i,c_{jk}],
\]
since $z_{jk}$ is central and the factor $[b_i,c_{jk}]$ cancels in the difference. Reversing $j,k$ inverts the equation, and $j=k$ gives an identity.

\begin{thm}\label{main}
Equations \eqref{compatible} and \eqref{pass} hold if and only if there is exactly one operator satisfying \eqref{rb} with $B(x_i)=b_i$ and $B(z_p)=c_p$ for $p\in I$. Every operator occurs. For fixed $b$ the solutions $c$ correspond bijectively to the extensions. Explicitly, set
\begin{equation}\label{recon}
 R(g)=\delta\alpha(g),\qquad d_g=R(g)^{-1}g,\qquad
 B(g)=\pr\alpha(g)\,F(d_g).
\end{equation}
Then $d_g\in D$ for every $g$.
\end{thm}

\subsection*{Integral coordinates}
Let $\pi$ denote the horizontal coordinate in the following model. Take $\Z^n\times\Z^I$ with product
\[
 (v,s)(w,t)=(v+w,s+t+\phi(v,w)),\qquad
 \phi(v,w)_{ij}=-v_jw_i .
\]
Bilinearity gives associativity, identity $(0,0)$ and inverse $(-v,-s+\phi(v,v))$. A commutator has horizontal coordinate zero and vertical entries $v_iw_j-v_jw_i$. Hence the model has class at most two, and $x_i\mapsto(e_i,0)$ induces a homomorphism from $G$. Its image contains the vertical basis via the $z_{ij}$ and projects onto $\Z^n$, proving surjectivity.

In $G$, centrality makes the commutator multiplicative in each argument. Expanding words proves that $D$ is generated by the $z_p$. The vertical basis images prove independence. Modulo $D$, the generators commute and their images project to the standard basis, so $\ker\pi=D$ and the coordinate homomorphism is injective. For $n\ge2$, a nonzero horizontal vector has nonzero wedge with some $e_j$. Thus $Z(G)=D$.

\newpage
\section{Proof of Theorem \ref{main}}
The graph method has precedents in the Lie group formulation of Jiang, Sheng and Zhu \cite[Proposition 3.4]{JSZ} and the finite-group criterion of Galt and Gubarev \cite[Proposition 10]{GG}. We give the argument for the present infinite group.

\subsection*{Necessity}
For an operator $B$ put
\[
 \gr_B=\{(gB(g),B(g)):g\in G\}.
\]
It is a subgroup. Indeed \eqref{rb} gives $B(1)=1$ by cancellation, and closure under multiplication follows from
\begin{equation}\label{delta}
 \delta(uv)=(\delta u)\,u_2\,(\delta v)\,u_2^{-1}.
\end{equation}
For inverses take $h=B(g)^{-1}g^{-1}B(g)$ in \eqref{rb}. Then $B(h)=B(g)^{-1}$ and the pair for $h$ is the inverse of that for $g$. The restriction of $\delta$ to the graph is bijective by construction.

When the second argument is central, \eqref{rb} reduces to $B(g)B(d)=B(gd)$. Hence $F=B|_D$ is a homomorphism, which yields \eqref{compatible}. Take $b_i=B(x_i)$ and $c_p=B(z_p)$. The graph contains each $A_i$ and every $\beta(d)$. It contains their commutators as well. Since $\delta[u,v]\in D$, any such commutator satisfies $\mathcal T(u,v)$. This proves \eqref{pass}.

The horizontal difference of the two coordinates of $\alpha(g)$ is a homomorphism to $\Z^n$ agreeing with $\pi$ on the generators. Hence $\pi R(g)=\pi g$, proving $d_g\in D$. Centrality of $D$ and \eqref{delta} give
\begin{equation}\label{form}
 \delta\bigl(\alpha(g)\beta(d)\bigr)=R(g)d .
\end{equation}
The graph contains $\alpha(g)\beta(d_g)$ and its difference is $g$. Reading the second component forces \eqref{recon}. This proves uniqueness whenever an operator exists.

\subsection*{Sufficiency}
Assume \eqref{compatible} and \eqref{pass}. Put $K=\beta(D)$. For any $u,v\in G^2$, the equality $\mathcal T(u,v)$ is equivalent to $[u,v]\in K$. Indeed the only possible preimage is $\delta[u,v]$, and the equation identifies the second coordinate. The difference and second coordinate together recover the first.

The first family in \eqref{pass} now gives $\alpha(D)\subseteq K$ by generation. The second gives
\[
 [\alpha(g),\beta(d)]\in K\qquad(g\in G,\ d\in D),
\]
by multiplicativity of commutators in each argument, first expanding $d$ and then $g$. In particular $\alpha(g)^{-1}\beta(d)\alpha(g)=[\alpha(g^{-1}),\beta(d)]\beta(d)\in K$.

\newpage
\linespread{1}\selectfont
Products of pairs of the form $\alpha(g)\beta(d)$ therefore have the same form. We claim that over each $t\in G$ there is exactly one such pair. Existence follows from \eqref{form} with $g=t$, $d=d_t$. For uniqueness write $p=\alpha(g)\beta(d)$ with $\delta p=t$. Then $\pi t=\pi g$ and $t^{-1}g\in D$, so
\[
 \alpha(t)^{-1}p=\alpha(t^{-1}g)\beta(d)\in K .
\]
Thus $p=\alpha(t)\beta(e)$, and \eqref{form} forces $e=R(t)^{-1}t=d_t$. This argument establishes uniqueness of the pair even when different words or choices of horizontal lift produce it.

Define $B$ by \eqref{recon}. The unique pair over $t$ is $(tB(t),B(t))$. Multiplication of the pairs over $g$ and $h$ yields a pair whose second coordinate is $B(g)B(h)$ and whose difference is $gB(g)hB(g)^{-1}$ by \eqref{delta}. Uniqueness gives \eqref{rb}. Finally $A_i$ and $\beta(d)$ are already pairs of the required form with differences $x_i$ and $d$. Thus $B(x_i)=b_i$ and $B(d)=F(d)$ for all $d\in D$, completing the proof. \hfill$\square$

\section{Evaluation and formal scope}
Given $g$ with horizontal vector $v$, one can use $y=\prod_i x_i^{v_i}$ in increasing order. Write $(P,Q)=\prod_i A_i^{v_i}$ in that order. The unique pair argument gives
\[
 B(g)=QF\bigl((PQ^{-1})^{-1}g\bigr).
\]
In fact any $y$ with $\pi y=v$ works if $(P,Q)=\alpha(y)$. The parameter set is generally infinite. Its membership test involves finitely many integer operations for a given tuple. No search bound on the sizes of solutions is required for the bijection.

In the accompanying Lean project, \texttt{ClassTwo.criterion} gives existence and uniqueness for a specified pair of tuples. The equivalences \texttt{extensions}, \texttt{rankThree} and \texttt{classification} give the fixed-generator, rank-three and unrestricted versions. The proof uses the lower central quotient itself. The coordinate model is proved isomorphic to that quotient.

\ai\ ChatGPT also wrote the accompanying Lean formalization.

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}